\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype,tikz}
\usepackage[letterpaper,margin=1in,top=.93in,bottom=.95in]{geometry}
\usepackage{enumitem}
\usepackage{hyperref}
\definecolor{navy}{RGB}{26,63,97}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,
  pdftitle={Maximin Shares When Teams Pool Goods},pdfauthor={Saman Farhat}}
\setlist{topsep=4pt,itemsep=3pt,parsep=0pt,leftmargin=1.7em}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\cost}{\operatorname{cost}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\calC}{\mathcal C}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{Maximin Shares When Teams Pool Goods}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={Maximin Shares When Teams Pool Goods},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{Maximin Shares When Teams Pool Goods}{Saman Farhat}

\begin{abstract}
\noindent
A person's maximin share is the value she can guarantee by dividing the goods into one bundle per person and choosing last. Suppose the goods are stored in advance. When a team meets, its members can divide only what they bring. The goods stay where they are between meetings. Extra copies may be bought, and their number is the cost.

If every pair can give both members their maximin shares, can everyone receive a share at once? For additive values the answer is yes, even with an odd number of people. The conclusion can fail for triples with just four people. We give a finite test for which families of teams admit such a failure. We also construct examples in which every group of more than half the people, but not all, can meet, yet serving everyone requires one extra copy.

We also ask what it costs to give each person at least one successful meeting. For additive values, everyone can have a partner without extra copies. For general monotone values, we determine the worst-case number of extra copies per original good by optimizing over rooted trees, each of which encodes a plan of meetings. Requiring every team to succeed has the same worst-case cost as serving everyone at once.
\end{abstract}

\section{Introduction}

Four neighbors keep a collection of tools in their homes. On a day when three of them work together, they bring the tools they have at home and divide them among themselves. They cannot use a tool kept by the fourth neighbor. On a different day, a different group of three may meet. The tools start each day in the same homes.

Suppose each neighbor has a personal target. If every group of three can meet its members' targets, it is tempting to think that all four neighbors can do so together. After all, they would have every tool at hand. But the divisions that work on different days may give the same tool to different people. There might be no way to reconcile them.

We use the \emph{maximin share} (MMS) of Budish~\cite{budish} as the target. Each person imagines dividing all the original goods into as many bundles as there are people. She evaluates the division by the bundle she values least. Her best such value is her MMS. A \emph{placement} records how many units of each good each person keeps. We may buy extra units and count them as the cost. The target stays fixed when someone stays home and when copies are bought. A meeting \emph{works} if the people present can divide their combined stock so that each reaches her target.

\paragraph{Can separate meetings be combined?}
With four people, if every pair works, the answer is immediate. Let two disjoint pairs meet. With five people, this argument leaves someone out. Our first result says that for \emph{additive} values, where a bundle is worth the sum of its item values, every pair working still suffices (Theorem~\ref{thm:pairs}). The conclusion holds for any population and uses the very same physical units.

The odd case turns on a small exchange. Suppose two people have divided their goods and a third person wants one of the pieces. Can the person who gives up that piece be compensated out of the goods held by others? We find a chain of willing recipients that makes the exchange possible. The same proof allows some targets above a proportional share, the value of all the goods divided by the number of people.

For triples the four neighbors' problem is real. With 24 goods and just two different additive valuations, every triple works, yet the four people need another copy to divide the goods fairly (Proposition~\ref{prop:four}). More generally, for every population of at least four, we construct such an example in which one placement serves every group containing more than half the population and fewer than all its members. We also construct failures for smaller teams, including teams of size \(k\) when there are \(2k+1\) people and \(k\ge3\) (Theorem~\ref{thm:gap}). A finite test lies behind these constructions. For any fixed family of teams, none of them the whole population, it decides whether some additive instance lets every team in the family work while the whole population cannot be served from the same stock (Lemma~\ref{lem:realize}).

For pairs, the range of the targets matters. Once values stop being additive, a maximin share can exceed a proportional share. Three agents with coverage valuations, which count the features supplied by the goods, can have every pair working on six goods while all three together need one extra copy (Proposition~\ref{prop:six}). Their shares lie above a proportional share. Up to that share the conclusion survives for all submodular values.

\paragraph{What if people can choose their partners?}
A weaker promise gives each person at least one team in which everyone present is served. We may now choose the placement. With additive values, giving everyone a partner this way costs no copies (Theorem~\ref{thm:oneall}). Requiring every pair to work can cost arbitrarily many~\cite[Theorem 1]{farhat}.

For general values that never decrease when goods are added, even finding one successful pair can require copies. Two people and four goods suffice. One values a bundle by the largest number of its goods in a row of a two-by-two square, the other by the largest number in a column. Each needs a whole row, or a whole column, to reach her maximin share. Every row and every column share a good. With four people the worst cases are known. On the grid of Section~\ref{sec:grid} with 256 goods, one pair needs 16 copies, giving everyone a partner needs 37, and serving every pair needs 81. Each number allows the organizer to choose the best placement for that promise. For monotone values we express each of the three worst-case costs per original good. For the weaker promise it is the least expected excess over a family of rooted trees, and a tree that attains it is a plan for the meetings (Theorem~\ref{thm:tree}). For each team size, requiring every team of that size to succeed has, in the worst case over instances, the same cost as serving everyone at once (Theorem~\ref{thm:univ}).

Sections~\ref{sec:pair} and~\ref{sec:larger} study what can be inferred from a fixed placement. Sections~\ref{sec:participation} and~\ref{sec:costs} ask how to choose the placement. For the weaker promise, a single host can attain the optimal worst-case guarantee. The challenge is to decide which guests should come together.

\subsection{Relation to earlier work}

Even with additive values, a simultaneous MMS allocation can fail to exist~\cite{kpw,fst}. One approach gives full shares to any prescribed subset of at most two thirds of the agents~\cite{partial}. We use such a result when all the goods can be kept with a common host. In general the locations matter. A division that uses all the goods need not be available to the people who meet.

A meeting of two resembles the test of \emph{pairwise maximin share} fairness, introduced by Caragiannis, Kurokawa, Moulin, Procaccia, Shah and Wang~\cite[Definition 4.3]{pmms}, but differs in both the division and the benchmark. In that test each agent compares her current award with what she could guarantee by repartitioning the two awards into two parts. Groupwise MMS, introduced by Barman, Biswas, Krishnamurthy and Narahari~\cite{gmms}, makes a similar comparison for each group containing her. In the epistemic pairwise test, an agent keeps her own award while considering another division of the remaining goods~\cite{epmms}. Here both partners can change their awards. They need one division that works for both, judged against their original population-wide shares.

When goods are divided among groups, several people may evaluate the same bundle~\cite{groups}. Sharing models may also allow several recipients to use a good at a cost~\cite{sharing}. In our model a physical unit can serve different people in alternative meetings. It has at most one recipient in any particular meeting.

Barman, Rammohan and Sethia~\cite{supply} study adjustments to supply for a simultaneous division. Akrami, Barman, Eden, Feldman, Fiat, Gal-Tzur, Rammohan and Sethia~\cite[Section 3.1]{akrami} give the sharp worst-case total number of extra copies for simultaneous MMS under monotone valuations. Their random choice of bundles and their grid example give our starting point for the cost bounds. There each agent is served once, in a single division of all the goods. We must also account for an agent choosing different bundles in overlapping meetings. The tree argument in Section~\ref{sec:tree} shows how to remove this freedom when proving a lower bound.

\section{Goods, placements and meetings}\label{sec:model}

Let \(N\) be a set of \(n\ge2\) agents and \(M\) a set of \(m\ge1\) distinct goods. We call them \emph{original}, since copies may be bought later. Each agent \(i\) has a valuation \(v_i:2^M\to\mathbb R_{\ge0}\) with \(v_i(\varnothing)=0\). We assume \emph{monotonicity}, so \(v_i(A)\le v_i(B)\) whenever \(A\subseteq B\). A valuation is \emph{additive} if \(v_i(A)=\sum_{g\in A}v_i(\{g\})\). We speak of additive and of monotone \emph{values}.

Write \([r]=\{1,\ldots,r\}\) for each positive integer \(r\), and let \(\sqcup\) denote disjoint union. Allow empty parts in the maximization. The \emph{maximin share} (MMS) and the \emph{proportional share} of \(i\) are
\[
 \mu_i=\max_{Q_1\sqcup\cdots\sqcup Q_n=M}\min_{j\in[n]}v_i(Q_j),
 \qquad \pi_i=\frac{v_i(M)}n .
\]
Thus \(\mu_i\) is the value of the worst part in her best partition of \(M\) into \(n\) bundles. A partition attaining the maximum is an \emph{MMS partition}. For additive values \(\mu_i\le\pi_i\), since the values of the parts of any partition average \(\pi_i\). Agent \(i\) \emph{accepts} a bundle \(A\subseteq M\) if \(v_i(A)\ge t_i\), where \(t_i\ge0\) is her \emph{target}. Unless stated otherwise \(t_i=\mu_i\).

Each original good \(g\) determines a \emph{type}, and we may buy extra units of a type. A \emph{placement} \(x\) gives each agent \(j\), now called a \emph{holder}, a nonnegative integer number \(x_{jg}\) of units of \(g\), with \(\sum_jx_{jg}\ge1\) for every \(g\). Define
\[
 H_j=\{g:x_{jg}>0\},\qquad
 \cost(x)=\sum_{g\in M}\left(\sum_{j\in N}x_{jg}-1\right).
\]
We call \(H_j\) the \emph{pile} of \(j\). The pile records types. The \emph{stock} of a set of agents records all physical units they hold. Two units of a type can serve two different agents, even if both units start at the same holder. An agent who receives a type counts it only once. The quantity \(\cost(x)\) is the number of extra copies bought.

A nonempty set \(C\subseteq N\) of agents is a \emph{team}. It \emph{works} under \(x\) if its members can receive acceptable sets \(A_i^C\subseteq M\), called \emph{awards}, such that
\begin{equation}\label{eq:stock}
             |\{i\in C:g\in A_i^C\}|\le\sum_{j\in C}x_{jg}
                      \qquad(g\in M).
\end{equation}
The left side counts the members who receive type \(g\), and the right side the units of \(g\) that the team holds. Unused units are allowed. We imagine the team \emph{meeting} and dividing what its members bring, and every meeting starts from the same placement \(x\). When the whole population \(N\) works, we call its awards a \emph{simultaneous allocation}.

For \(1\le k\le n\), a \(k\)-team has exactly \(k\) members. Each \emph{promise} in the next table states which teams must work. The cost named beside a promise is the least \(\cost(x)\) over all placements that fulfill it, with every target at its MMS.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Cost & Promise & Requirement\\
\midrule
\(E_k\)& One team & Some \(k\)-team works.\\
\(B_k\)& Participation & Each agent belongs to a working \(k\)-team.\\
\(T_k\)& Universal service & Every \(k\)-team works.\\
\(S\)& Simultaneous service & The entire population works.\\
\bottomrule
\end{tabular}
\end{center}
A stronger promise cannot cost less, which gives \(E_k\le B_k\le T_k\). For \(T_k\le S\), store a simultaneous allocation with its recipients and place any unused originals anywhere. Every agent then holds her own award, so every \(k\)-team works. For the equality, suppose \(k\mid n\) and partition the population into \(k\)-teams. Each works under a placement of cost \(T_k\), and the teams are disjoint, so their divisions use disjoint physical units and together form a simultaneous allocation. Thus
\begin{equation}\label{eq:div}
       E_k\le B_k\le T_k\le S,\qquad T_k=S\quad\text{if } k\mid n .
\end{equation}
Also \(E_1=0\), \(B_1=T_1=S\) and \(E_n=B_n=T_n=S\). One agent can be given every original. If each agent accepts her own pile, the piles form a simultaneous allocation. The only \(n\)-team is \(N\).

\section{Why every pair suffices for additive values}\label{sec:pair}

\begin{theorem}[From pairs to everyone]\label{thm:pairs}
Suppose values are additive and \(0\le t_i\le\pi_i\) for every agent \(i\). If every pair works under a placement, its stock admits a simultaneous allocation at the same targets. In particular, \(T_2=S\) on every additive instance.
\end{theorem}

The proof has two steps. We first reduce the theorem to a sufficient condition for a fixed placement, Theorem~\ref{thm:transfer}. We then verify that condition in Section~\ref{sec:graph} by an argument on a directed graph. Here is the idea.

For even \(n\), pair off the agents. For odd \(n\), it suffices to serve any odd number of agents from their own combined stock, since an even number is then left to pair off. If someone accepts her own pile, we are done. Otherwise all targets are positive, because an agent with zero target accepts the empty bundle. Each agent \(i\) must then accept someone else's pile. Indeed the piles cover \(M\), so
\[
                  \sum_{j\in N}v_i(H_j)\ge v_i(M)\ge nt_i,
\]
and some pile is worth at least \(t_i\) to her.

Draw an arrow from each agent to a holder whose pile she accepts. Following arrows from any agent must eventually repeat a vertex. A directed cycle follows arrows back to its start with no other repetition. A cycle of odd length solves the problem. Give each agent on it the pile of the next holder, then pair off the rest.

What if all cycles are even? Suppose \(a\) and \(b\) would both accept the pile of \(w\), so that arrows \(a\to w\) and \(b\to w\) exist. Let \(a,b\) divide their own goods. If \(w\) accepts one of the two pieces, give her that piece. Its former recipient can take the pile of \(w\). This serves three agents. We will allow a path of agents in place of each of the two arrows to \(w\).

\subsection{What an outsider can take}\label{sec:split}

The exchange needs to know what an agent can obtain from the piles of two others. Fix three distinct agents \(i,a,b\), and think of \(i\) as an \emph{outsider} to the pair \(a,b\). Consider splitting the piles of \(a,b\) as follows. A type at both holders goes to both sides. A type at just one holder goes to one side. Define
\begin{equation}\label{eq:split}
 d_i(a,b)=\min_{\substack{A\cup B=H_a\cup H_b\\ A\cap B=H_a\cap H_b}}
                   \max\{v_i(A),v_i(B)\}.
\end{equation}
The outsider \(i\) values both sides. This is a two-part minimax share with the common types present on both sides. For the minimax share of a set of goods see Feige~\cite[Section 4.1]{feige}. Even in the least favorable split, at least one side is worth \(d_i(a,b)\) to \(i\), and the best split shows that no larger value can be guaranteed.

\begin{lemma}[Spare units]\label{lem:spare}
For monotone values, any successful division by a team can be enlarged so that each type goes to at least as many recipients as there are team members holding it. For a pair \(a,b\), at least one of the enlarged awards is worth \(d_i(a,b)\) or more to any given outsider \(i\).
\end{lemma}
\begin{proof}
If \(h\) team members hold a type and \(r<h\) receive it, there are at least \(h-r\) units left. Give them to \(h-r\) further members, of whom there are at least \(h-r\). Monotonicity preserves success. For a pair, a type with one holder may already have two recipients. Ignore one occurrence of each such type when comparing the awards with~\eqref{eq:split}. The two subsets left form an allowed split. The actual awards still contain these subsets, so one of them is worth at least \(d_i(a,b)\) to \(i\).
\end{proof}

An exchange needs more than an arrow. Agent \(i\) must accept a pile, and she must also accept a piece of whatever division its holder makes with a partner. The following condition makes this precise and needs no additivity: Theorem~\ref{thm:transfer} below holds for monotone values. Each agent chooses either two other holders or just one. The second option asks for a guarantee against any partner of that holder.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Choose distinct \(a,b\) other than \(i\). Agent \(i\) accepts both piles and \(d_i(a,b)\ge t_i\).
\item Choose \(a\ne i\). Agent \(i\) accepts \(H_a\) and \(d_i(a,b)\ge t_i\) for every \(b\notin\{i,a\}\).
\end{enumerate}

\begin{theorem}[A sufficient condition for a fixed placement]\label{thm:transfer}
Suppose \(n\) is odd and every pair works. If some agent accepts her own pile, or every agent can make one of the choices above, the stock admits a simultaneous allocation.
\end{theorem}

We first show how this implies Theorem~\ref{thm:pairs}. The proof of Theorem~\ref{thm:transfer} follows in Section~\ref{sec:graph}.

\paragraph{A bound from the piles.}
Assume additive values and odd \(n\ge3\). Set \(h_{ij}=v_i(H_j)\). Among the \(n-1\) entries with \(j\ne i\), let \(P_i,Q_i,L_i\) be the largest, second largest and smallest, counting ties. Choose \(a_i\ne i\) attaining \(P_i\). Put
\begin{equation}\label{eq:bound}
 b_i=\max\left\{h_{ii},Q_i,\frac{P_i+L_i}{2}\right\},
 \qquad
 c_i=\max\left\{h_{ii},Q_i,\min_{j\notin\{i,a_i\}}d_i(a_i,j)\right\}.
\end{equation}
The bound \(b_i\) uses only the values of the piles. The bound \(c_i\) also uses the split values \(d_i(a_i,j)\) against every possible partner \(j\) of \(a_i\). The next result shows that agent \(i\) can make a choice whenever her target is at most \(c_i\).

\begin{corollary}\label{cor:split}
For odd \(n\) and additive values, if every pair works and \(t_i\le c_i\) for every \(i\), the same stock serves everyone. Moreover,
\begin{equation}\label{eq:chain}
 c_i\ \ge\ b_i\ \ge\ \frac1n\sum_jh_{ij}\ \ge\ \pi_i .
\end{equation}
\end{corollary}
\begin{proof}
Every split in~\eqref{eq:split} preserves the total value of the two piles, so its larger side is worth at least half of that total. Keeping the original piles is one such split. Consequently
\[
             \frac{h_{ia}+h_{ib}}2\le d_i(a,b)\le\max\{h_{ia},h_{ib}\}.
\]
Suppose nobody accepts her own pile. If \(Q_i\ge t_i\), the two holders of the largest outside piles give choice (i) by the lower bound. Otherwise \(Q_i<t_i\), so the minimum in \(c_i\) must be at least \(t_i\). By the upper bound \(d_i(a_i,j)\le P_i\) for every \(j\), so \(P_i\ge t_i\). Thus \(i\) accepts \(H_{a_i}\), and \(a_i\) gives choice (ii). Apply Theorem~\ref{thm:transfer}.

The lower bound on \(d_i\) gives \(c_i\ge b_i\). The two extreme outside entries sum to at most \(2b_i\). The other \(n-3\) outside entries are at most \(Q_i\), and \(h_{ii}\le b_i\). This proves the middle inequality in~\eqref{eq:chain}. Every original occurs somewhere, giving the last inequality.
\end{proof}

Thus targets up to proportionality suffice without computing an optimal split. In particular an optimal placement for \(T_2\) suffices for \(S\). Together with~\eqref{eq:div} this proves Theorem~\ref{thm:pairs}, subject to Theorem~\ref{thm:transfer}, which we prove next.

\subsection{Finding an odd set of agents}\label{sec:graph}

To prove Theorem~\ref{thm:transfer}, keep only the arrows from each agent to the holder or holders chosen in (i) or (ii). Think of the agents as the vertices of a directed graph. A \emph{successor} of a vertex is the endpoint of an arrow leaving it, so every vertex has one or two successors. A \emph{directed path} follows arrows without repeating a vertex. \emph{Length} counts arrows in a path or cycle. In particular a path of odd length has an even number of vertices.

\begin{lemma}\label{lem:graph}
Let a directed graph have an odd number of vertices, no arrows from a vertex to itself, and one or two distinct successors at every vertex. It has an odd directed cycle, or there are distinct vertices \(w,a,b\) with the following properties.
\begin{enumerate}
\item The successors of \(w\) are either \(a,b\) or just \(a\).
\item There is an odd path from \(a\) to \(w\) avoiding \(b\), and an odd path from \(b\) to \(w\) avoiding \(a\).
\end{enumerate}
The paths may share other vertices.
\end{lemma}

Such a triple is what the exchange needs: \(w\) has chosen \(a\), or \(a\) and \(b\), and the two odd paths bring goods back to \(w\). When every vertex has two successors, the minimum outdegree
hypothesis of Thomassen's theorem~\cite[Theorem 6.2]{thomassen}
is met. The two directed cycles supplied by the theorem meet in
exactly one vertex. If neither cycle is odd, their first successors
are distinct; deleting the first arrow of each cycle gives the two
odd return paths, and each path avoids the other successor. The
proof below also covers vertices with just one successor.

\begin{proof}
Suppose all cycles are even and no such triple exists. A \emph{sink component} is a maximal set of mutually reachable vertices with no arrow leaving it. Every vertex reaches one, since contracting the maximal mutually reachable sets gives a finite acyclic graph. Choose any sink component. It contains a directed cycle, since each vertex has a successor inside it. Choose a longest one and write \(\ell\) for its length.

\emph{The cycle contains the whole component.}
Otherwise some cycle vertex \(w\) has an arrow to a vertex \(b\) off the cycle in this component. Let \(a\) follow \(w\) on the cycle. Follow a shortest path from \(b\) back to the cycle, first reaching it at \(y\). If \(y=a\), replacing \(w\to a\) by the detour lengthens the cycle. Otherwise continue from \(y\) along the cycle to \(w\), which avoids \(a\) since \(a\) comes just after \(w\). The cycle path from \(a\) has length \(\ell-1\). The return path from \(b\) has odd length as well, because prepending \(w\to b\) gives a directed cycle and every directed cycle is even. They give the forbidden triple.

\emph{There are no extra arrows on the cycle.}
Write its vertices as \(x_0,\ldots,x_{\ell-1}\) in cyclic order, and call an arrow other than \(x_i\to x_{i+1}\) \emph{extra}. If there is one, rotate the numbering so that \(x_0\to x_d\) has greatest forward distance \(d>1\) among all arrows in the component. Its return cycle has length \(1+\ell-d\), so \(d\) is odd and at least three. Put \(w=x_{\ell-1}\) and \(a=x_0\).

If \(w\) has only one successor, set \(b=x_2\). Otherwise let \(b=x_j\) be its second successor. Its forward distance \(j+1\) is odd by the same parity argument, and at most \(d\). Thus \(j\) is even and \(2\le j<d\). In both cases go from \(a\) to \(x_d\) and continue around to \(w\). This path has odd length \(\ell-d\) and skips \(b\). The ordinary cycle path from \(b\) to \(w\) is odd and skips \(a\), again a contradiction.

\emph{No arrow enters the component.}
If an arrow \(b\to y\) enters it, take the two consecutive arrows \(w\to a\to y\) on the cycle. The cycle path from \(a\) to \(w\) and the path from \(b\) through \(y\) to \(w\) each have length \(\ell-1\) and avoid the opposite starts. This includes a two-cycle, when \(y=w\). By the previous paragraph \(w\) has no extra arrow, so \(a\) is its only successor and \((w,a,b)\) is a forbidden triple.

Every sink component is therefore an isolated even cycle. Every vertex reaches a sink component, so these cycles cover the graph. The graph would have an even number of vertices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
We have already dealt with an acceptable own pile and with an odd cycle. Otherwise take \(w,a,b\) from Lemma~\ref{lem:graph}. By either choice of \(w\) we have \(d_w(a,b)\ge t_w\): in (i) this is part of the choice, and in (ii) it holds for every \(b\ne w,a\). Let \(a,b\) divide their goods, which they can since every pair works, and enlarge the awards as in Lemma~\ref{lem:spare}. Give \(w\) an enlarged award she accepts. Call its former recipient \(u\), and let the other member \(v\) keep her award.

It remains to serve \(u\). Use the odd path from \(u\) to \(w\) avoiding \(v\). Give each vertex before \(w\) one unit of every type held by its successor on the path. Each recipient accepts this pile, because her arrow to the successor records that she accepts the successor's pile. The supplying holders are the vertices of the path after \(u\). They are distinct and exclude both \(u\) and \(v\), whose stock was used for the two awards. So all units used come from these agents. The path has an even number of vertices and serves them all, and \(v\) makes one more. An odd number of agents is served, so we pair off the rest. Figure~\ref{fig:exchange} shows one such transfer.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.08cm,y=.86cm,>=stealth,
    agent/.style={circle,draw=navy,minimum size=18pt,inner sep=1pt},
    flow/.style={->,semithick,draw=navy},every node/.style={font=\small}]
\node[agent] (v) at (0,0) {\(v\)};
\node[agent] (u) at (2.4,0) {\(u\)};
\node[agent] (s) at (4.9,0) {\(s\)};
\node[agent] (t) at (7.4,0) {\(t\)};
\node[agent] (w) at (9.9,0) {\(w\)};
\node[draw=navy,rounded corners=2pt,fill=navy!5,inner sep=4pt,minimum width=3cm] (stock) at (1.2,1.5) {Stock of \(u\) and \(v\)};
\draw[flow] (stock.south -| v) -- node[right] {\(v\)'s award} (v);
\draw[flow] (stock.east) -| node[pos=.25,above] {\(u\)'s award} (w);
\draw[flow] (s) -- node[midway,above] {\(H_s\)} (u);
\draw[flow] (t) -- node[midway,above] {\(H_t\)} (s);
\draw[flow] (w) -- node[midway,above] {\(H_w\)} (t);
\end{tikzpicture}
\caption{The arrows show where the goods go, opposite to the acceptance arrows. Along the acceptance path \(u\to s\to t\to w\), the piles \(H_s,H_t,H_w\) travel backwards to \(u,s,t\). The original stock of \(u,v\) supplies two awards, one for \(v\) and one for \(w\).}\label{fig:exchange}
\end{figure}

\subsection{When indivisibility helps}

Table~\ref{tab:split} shows that the split bound can beat the pile bound. Three agents 0, 1 and 2 hold \(abc,def,gh\), respectively, where a string denotes the set of its goods. Their values are additive and all targets are 60.
\begin{table}[ht]
\centering
\begin{tabular}{@{}crrr@{\hspace{1.5em}}rrr@{\hspace{1.5em}}rr@{\hspace{1.5em}}rr@{}}
\toprule
Agent & \(a\)&\(b\)&\(c\)&\(d\)&\(e\)&\(f\)&\(g\)&\(h\)&\(b_i\)&\(c_i\)\\
\midrule
0&50&1&1&30&30&30&20&1&55.5&60\\
1&30&30&30&30&20&1&20&1&55.5&60\\
2&30&30&30&1&1&20&1&50&56&60\\
\bottomrule
\end{tabular}
\caption{Each agent can rely on two of her three 30-valued goods staying together in a split of the two outside piles. No single good reaches the target.}\label{tab:split}
\end{table}

To each agent the best outside pile has three goods worth 30 each. Every split of the two outside piles puts at least two of those goods on one side. Putting exactly two there and everything else on the other side attains 60 as the larger value. Thus \(c_i=60\) for all three agents, strictly above each \(b_i\). So every agent can make a choice at the target, although the values of the piles alone do not show this for any of them.

For the pairs \(01,02,12\), respectively, use the awards \((def,abc)\), \((ag,bc)\), and \((deg,fh)\). The only acceptable-pile arrows are \(0\to1\), \(1\to0\) and \(2\to0\). There is no odd cycle. In the meeting of 1 and 2, agent 0 accepts \(deg\). Agent 1 can take \(abc\) from 0, while 2 keeps \(fh\). This is the exchange in the proof with \(w=0\).

The bound \(c_i\) is sufficient. Its value need not be the best a particular agent can obtain. The next result shows that it can be exact, even when every pair can meet a higher target. Recall that values are strictly positive if every good has positive value.

\begin{proposition}[Sharpness for one agent]\label{prop:sharp}
For each odd \(n\ge3\) there are strictly positive additive values and a placement of the originals with the following properties. All agents other than 0 require their MMS, equal to one. Every pair works even if agent 0 asks for one. With the other targets fixed, the largest simultaneous award value for agent 0 is exactly
\[
                      c_0=b_0>\pi_0,\qquad c_0<1 .
\]
\end{proposition}

Here a simultaneous award value for agent 0 is the value to her of her award in some simultaneous allocation, and the largest one is taken over the allocations from the same stock in which every other agent meets her target. Appendix~\ref{app:sharp} proves the proposition. It also gives a nine-good example in which increasing a single target by any sufficiently small amount above the proportional share breaks the implication from pairs.

\subsection{Where additivity matters}\label{sec:six}

A \emph{coverage valuation} counts the distinct features provided by the goods in a set. It is submodular, meaning that the gain from adding a good cannot increase as the set grows. The conclusion \(T_2=S\) can fail for these valuations.

\begin{proposition}\label{prop:six}
Three agents with coverage valuations on six goods can have \(T_2=0\) and \(S=1\), with best simultaneous fraction of MMS on the originals equal to \(2/3\). For three agents and at most five goods, every pair working at MMS implies a simultaneous allocation from the same stock for all monotone values.
\end{proposition}
\begin{proof}
The example adapts the six-good obstruction of Christodoulou et al.~\cite[Theorem 5]{christ}. We retain two valuations, scaled by three, and change the third to allow the pair meetings. For the earlier obstruction using two identical matchings and a cyclic shift, see Ghodsi et al.~\cite{ghodsi}.

Arrange the goods in three columns \(12,34,56\). The odd goods are small and the even goods large. Ben and Cara count three features. The small good in column \(j\) supplies feature \(j\), and the large good there supplies the other two features. Alice counts the columns touched and adds one if any large good is present. Her additional feature is thus common to all large goods.

Ben and Cara can use the columns as their MMS partitions. Alice can use \(23,45,61\). Her share is also three since any partition has a part of size at most two, worth at most three. Place \(12,36,45\) with Alice, Ben and Cara, respectively. When Alice meets either partner, they exchange piles. Ben and Cara together use \(34,56\). Thus every pair works.

To give everyone more than two requires three pairs of goods, each with a large good. Indeed, one good is never enough, and two small goods are worth two to everyone. As there are three large goods, each pair has exactly one. For Alice to reach three, her pair must touch two columns. For Ben and Cara to reach three from one large and one small good, the two must lie in the same column. Only one complete column remains besides Alice's pair, so Ben and Cara cannot both reach three. Giving out the columns attains two for Alice and three for the others. One extra unit of good 1 allows awards \(156,12,34\) in that order.

Now take at most five original goods and any placement serving every pair, and argue that a simultaneous allocation must exist. Assume nobody accepts her own pile, so all shares are positive; otherwise the other two agents can be paired off. The MMS partition of the first agent has three nonempty parts, so one is a singleton \(\{g\}\). Give it to her. Each other agent has two disjoint acceptable parts avoiding \(g\) in her own partition. If a part from one can be paired disjointly with a part from the other, these two parts and \(\{g\}\) form a simultaneous allocation. Otherwise the four intersections between a part of one and a part of the other are nonempty. They are disjoint, since the parts within each partition are disjoint, and they avoid \(g\). So they exhaust all four possible remaining goods. In both partitions the part containing \(g\) was therefore \(\{g\}\). All three agents accept \(g\), including its holder, a contradiction.
\end{proof}

In this example the shares are three, above the proportional shares \(4/3,1,1\). So the targets lie beyond the range of Theorem~\ref{thm:pairs}. Within that range, the implication at targets \(t_i\le\pi_i\) survives for all monotone submodular valuations. Fix an order of the goods. Give each good weight equal to agent \(i\)'s gain when it is added to its predecessors~\cite[Proposition 3.2]{bach}. These nonnegative weights sum to \(v_i(M)\). On any subset they sum to at most its value, by adding just that subset in the same order and using diminishing returns. For odd populations, repeat the argument of Corollary~\ref{cor:split} with weights in place of values, using~\eqref{eq:bound} and~\eqref{eq:chain} to choose the arrows. Each chosen pile and one side of every required split reach the actual target in weight, and so in value. Apply Theorem~\ref{thm:transfer} to the original meetings.

\section{When larger teams can save a copy}\label{sec:larger}

When \(k\mid n\), disjoint \(k\)-teams serve everyone by~\eqref{eq:div}. For additive values Theorem~\ref{thm:pairs} covers all remaining cases with \(k=2\). Triples behave differently already at \(n=4\).

\begin{proposition}\label{prop:four}
Four agents with two strictly positive additive valuations on 24 goods, agreeing on the strict ranking of all goods, can have
\[
                      (T_1,T_2,T_3,T_4)=(1,1,0,1).
\]
\end{proposition}

In the example each agent stores six goods. Any three can form three acceptable bundles of six. Yet the twelve goods that could serve the first two agents never complement twelve that could serve the others. Appendix~\ref{app:four} gives the values, the divisions and the finite check.

We next construct failures for whole families of teams. Call a team a \emph{proper majority} if it has more than \(n/2\) and fewer than \(n\) members. Write \(n\bmod k\) for the remainder on dividing \(n\) by \(k\).

\begin{theorem}[Larger teams]\label{thm:gap}
In each of the following cases there exist strictly positive additive valuations with \(S=1\) and a single placement of the originals serving all the teams indicated.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{part:major} For every \(n\ge4\), all proper majorities.
\item\label{part:rem} For \(2\le k<n\) and \(n\bmod k\ge2\), all \(k\)-teams.
\item\label{part:cycle} For \(k\ge3\) and \(n=2k+1\), all \(k\)-teams and all teams of sizes \(k+2,\ldots,2k\).
\end{enumerate}
In each case every agent's MMS equals her proportional share.
\end{theorem}

So a placement of the originals costs nothing, the teams listed all work, and still one extra copy is needed to serve everyone. In part~\ref{part:cycle} the missing size \(k+1\) is necessary. A single working team of that size and its complement would serve everyone.

\subsection{A finite test for a family of teams}\label{sec:matching}

Fix \(n\ge4\) and a family \(\calC\) of \emph{proper} teams, that is, teams other than \(N\) itself, each of size between two and \(n-1\). Imagine writing each holder's name on her original pile \(H_j\). Name one piece \(B^C_j\) per member \(j\) in a proposed division for each \(C\in\calC\). Agent \(i\) \emph{approves} a piece if she is to find it acceptable. We specify the approvals before constructing actual goods.

For each agent \(i\), choose rational scores \(a_{ij}\), \(j\in N\), with sum zero. Every entry must be nonzero. For every \(C\in\calC\) that omits \(i\), also require \(a_i(C)=\sum_{j\in C}a_{ij}\ne0\). The approvals follow the signs of the scores.
\begin{enumerate}
\item Agent \(i\) approves \(H_j\) exactly when \(a_{ij}>0\).
\item Among the pieces of a team containing \(i\), she approves only \(B^C_i\).
\item For a team omitting \(i\), she approves one piece of our choice if \(a_i(C)>0\), and none otherwise. Fix this choice for each such \(i,C\).
\end{enumerate}

A \emph{selection} uses the divisions of any disjoint subfamily of \(\calC\), possibly empty, and the piles of the remaining holders. This gives \(n\) pieces. A \emph{matching} assigns them bijectively to agents who approve them. The scores and choices \emph{block} the family if no selection admits a matching. One must test partial selections as well as those using the maximum number of teams.

\begin{lemma}[Realizing the approvals]\label{lem:realize}
For fixed \(N,\calC\) the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Some additive instance has a placement and targets \(0\le t_i\le\pi_i\) such that all teams in \(\calC\) work but no simultaneous allocation from that stock meets the targets.
\item There are scores and choices blocking \(\calC\).
\item Some strictly positive additive instance with \(\mu_i=\pi_i\) for all \(i\) has \(S=1\) and a placement of the originals serving \(\calC\) at MMS.
\end{enumerate}
For team sizes at most \(K<n\), \textup{(iii)} needs only \(O_K(n^2+\sum_{C\in\calC}|C|)\) goods, where the constant may depend on \(K\). For all \(k\)-teams this gives \(O_k(n^k)\) goods for fixed \(k\ge2\).
\end{lemma}

\begin{proof}
For (i) to (ii), start row \(i\) with the entries \(v_i(H_j)-t_i\). Their sum is nonnegative, because the piles cover \(M\) and \(t_i\le\pi_i\). Lower entries until the sum is zero. Make a small perturbation in the zero-sum space to obtain rational entries, keeping all strictly negative entries and outside team sums negative. Avoid zero entries and zero outside sums. This is possible because the forbidden equalities form finitely many proper hyperplanes, as the teams are nonempty and proper. A positive final entry or sum was therefore nonnegative at the start.

Take one successful division for each team and enlarge it by Lemma~\ref{lem:spare}. For every outsider \(i\),
\[
                 \sum_{j\in C}v_i(B_j^C)\ \ge\ \sum_{j\in C}v_i(H_j).
\]
When \(a_i(C)>0\), the right side was at least \(|C|t_i\) at the start, so some piece of the enlarged division is worth at least \(t_i\) to \(i\). Let \(i\) approve that piece. Every approval now corresponds to an acceptable award: a pile by the same argument, and a member's own piece because the division succeeds. A matching would use disjoint physical stocks to meet every target, contrary to (i).

For (ii) to (iii), Appendix~\ref{app:realize} constructs goods so that a simultaneous allocation would have to use one of the selections or one of two additional partitions. The latter certify the shares but cannot serve everyone. Finally, (iii) implies (i) by taking \(t_i=\mu_i\).
\end{proof}

The blocking property can be decided by enumeration: enumerate the signs of the entries and outside team sums together with the choices in rule 3, test whether scores with these signs exist, and check the matchings. After a common scaling, strict signs can be replaced by lower bounds of 1 or upper bounds of \(-1\). For all \(k\)-teams the test decides whether there is \emph{any} additive instance with \(T_k<S\). A placement costing less than \(S\) cannot admit a simultaneous allocation, so such an instance satisfies (i) with \(t_i=\mu_i\). Conversely, (iii) witnesses a strict gap.

\subsection{How a team can prevent an exchange}\label{sec:lock}

We now build blocking scores. Give each agent \(i\) a favorite holder \(f(i)\). Set \(a_{i,f(i)}=n-1\) and all other entries in row \(i\) to \(-1\). The row sums to zero. For a proper team \(C\) the sum \(a_i(C)\) is positive exactly when \(f(i)\in C\). An outsider \(i\) is \emph{eligible} for \(C\) when \(f(i)\in C\).

Suppose \(C\) contains some \(h\) with \(f(h)\in C\). Call \(C\) \emph{locked}. Choose one such \(h\) and direct all eligible outsiders to \(B^C_h\), meaning that this is the piece they approve. Consider a selection using \(C\). The favorite pile of \(h\) is gone, because \(f(h)\) belongs to \(C\) and the division of \(C\) is used instead. No other selected team contains that favorite, since selected teams are disjoint. So among the available pieces, \(h\) approves only \(B^C_h\) and must take it. Every other piece of \(C\) is approved by an outsider only if she is eligible for \(C\), and all eligible outsiders approve just the piece that \(h\) has taken. No outsider can receive any piece of \(C\), so all its members keep their pieces.

\begin{proof}[Proof of Theorem~\ref{thm:gap}\ref{part:major} and \ref{part:rem}]
For proper majorities let \(\ell\) be the largest odd integer below \(n\). Put \(\ell\) agents on a directed cycle of favorites and arrange the remaining one or two in a path leading into it. A team without an internal favorite can contain at most \(\lfloor\ell/2\rfloor\) cycle vertices and at most one other vertex. Hence every proper majority is locked.

Two majorities cannot be disjoint, so a selection uses at most one. If no team is selected, the favorite map fails to be a bijection, so the piles cannot be matched to the agents who approve them. If a majority is selected, the outsiders must permute their own piles along favorite arrows. Their nonempty set would be closed under \(f\), so it would contain the cycle of favorites, which has \(\ell\) vertices. But it has fewer than \(n/2<\ell\) vertices. No selection works.

For the remainder condition, make one holder everyone's favorite. A selection of disjoint \(k\)-teams covers a multiple of \(k\) agents and leaves at least two piles, since \(n\bmod k\ge2\). Only the pile of that favorite holder is approved by anyone, so at least one remaining pile has no approver. The choices inside teams are immaterial. In both cases the scores and choices block the family, so Lemma~\ref{lem:realize} applies.
\end{proof}

\subsection{Two disjoint teams and one agent left over}

\begin{proof}[Proof of Theorem~\ref{thm:gap}\ref{part:cycle}]
Put \(2k\) agents on a directed cycle numbered from 0. Let \(f(i)\) be the next vertex and let \(f^r(i)\) mean \(r\) steps forward. Add agent \(d\) with \(f(d)=0\). Use the locked rule for every locked team. A team of size at least \(k+2\) is always locked, since at most \(k\) nonconsecutive cycle vertices can be chosen.

It remains to direct the eligible outsiders of unlocked \(k\)-teams.
\begin{itemize}
\item If a team \(B\) omits \(d\), it must consist of alternating cycle vertices. Direct each eligible cycle outsider \(i\) to the piece labelled \(f^3(i)\) in \(B\), which belongs to \(B\) since it has the parity of \(f(i)\). If \(d\) is eligible, choose any piece of \(B\).
\item If a team \(A\) contains \(d\), choose a cycle vertex \(z\in A\) with \(f^2(z)\notin A\). Such a vertex exists because \(A\) contains \(k-1\) cycle vertices and each orbit of \(f^2\) has size \(k\). Direct every eligible outsider to the piece labelled \(z\).
\end{itemize}
Recall what an agent approves: her favorite pile, her own piece in a selected team that contains her, and the piece of a selected team for which she is eligible.

No one favors \(d\). If no selected team contains \(d\), the pile \(H_d\) is approved by nobody, so no matching exists. If \(d\) is in a selected team, her piece is approved by nobody else: in a locked team the eligible outsiders were all sent to the piece of another member, and in an unlocked team they were all sent to the piece labelled \(z\). So \(d\) must keep her piece.

\emph{One team selected.}
Let a single locked team containing \(d\) be selected. Its members keep their pieces. The agents left form a nonempty proper subset of the cycle, and each approves only her favorite's pile. If a favorite lay inside the team, its owner would be an eligible outsider sent to a piece that a member keeps. So the remaining set would have to be closed under \(f\), which no nonempty proper subset of a cycle is.

Now let a single unlocked team \(A\) containing \(d\) be selected. Its cycle members are nonconsecutive, and \(0\notin A\). Some cycle member \(y\ne z\) lies in \(A\), since \(k\ge3\) gives at least two cycle members. Only \(y\) can take her piece, because every eligible outsider was sent to the piece labelled \(z\). So \(y\) must take it. Her favorite \(f(y)\) lies outside \(A\), and the pile \(H_{f(y)}\) must go to an agent who approves it. Such an agent has \(f(y)\) as her favorite, so she is \(y\), or \(d\) in case \(f(y)=0\). Both must keep their team pieces. Again no matching exists.

\emph{Two teams selected.}
Both have size \(k\), since sizes \(k\) and \(k+2\) do not fit together. If neither contained \(d\), both would consist of alternating cycle vertices and would coincide. So exactly one contains \(d\); call it \(A\), and call the other \(B\). Let \(x\) be the remaining cycle vertex. In a matching, map each agent to the label of her piece, using \(x\) as the label of \(H_x\). This is a permutation of the agents. The pile \(H_{f(x)}\) is held inside a team, so \(x\) must take a team piece, and the permutation must have a cycle through \(x\) of length at least two. It cannot enter a locked team or displace \(d\).

If both teams are locked, this is impossible. Suppose only \(B\) is locked. The agent \(x\) has an approved piece only if \(f(x)\in A\), and then her only piece is the one labelled \(z\). For \(z\), her own piece is gone, and she can return to \(x\) only by taking \(H_x\), which requires \(f(z)=x\). Together these give \(f^2(z)=f(x)\in A\), contradicting \(f^2(z)\notin A\).

Finally suppose \(B\) is unlocked. Then \(B\) is alternating. Agent \(x\) points to \(f^3(x)\) in \(B\), since the pile \(H_{f(x)}\) is held inside \(B\) and \(x\) is not eligible for \(A\). The intended recipient \(f^3(x)\) has lost her own piece. Her favorite pile \(H_{f^4(x)}\) is unavailable, because \(f^4(x)\) lies in \(A\): it has the parity of \(x\), it is not in \(B\), and it is not \(x\) itself since \(2k\ge6\). If \(A\) is locked, the piece of \(A\) that she approves is kept by a member, and the path stops. If \(A\) is unlocked, she must take the piece labelled \(z\), to which every eligible outsider of \(A\) is directed. The cycle members of \(A\) are the parity class of \(x\) with \(x\) removed, so \(f^2(z)\), which has the parity of \(z\), equals \(x\). Now \(z\) has lost her own piece, and her favorite \(f(z)\) lies in \(B\). As an eligible outsider of \(B\), she must take its piece labelled \(f^3(z)=f(x)\). Finally \(f(x)\) has lost her own piece, her favorite \(f^2(x)\) lies in \(A\), and the piece of \(A\) that she approves is already taken by \(f^3(x)\). So the chain of forced requests never returns to \(x\), and there is no cycle through \(x\).

These cases exhaust all selections, so the scores and choices block the family, and Lemma~\ref{lem:realize} applies.
\end{proof}

For example, on a six-cycle take \(x=0\), \(B=\{1,3,5\}\) and \(A=\{2,4,d\}\). Both teams are unlocked and \(z=4\). The successive requests are \(0\to3\to4\to1\to4\). Agent 0 takes the piece of 3, agent 3 must take the piece of 4, agent 4 must take the piece of 1, and agent 1 then finds both pieces she approves taken. The agent left out cannot be part of the required permutation cycle.

\section{When agents can choose a team}\label{sec:participation}

Until now we have required every team of a given size to work. Suppose instead that each agent needs just one successful meeting. This is the participation promise \(B_k\). We can now choose where to keep the goods.

\begin{theorem}\label{thm:oneall}
On every additive instance \(E_k=B_k\) for \(2\le k\le n\). One host can hold the entire stock in an optimal placement. In particular \(B_2=0\).
\end{theorem}
\begin{proof}
Suppose \(k>n/2\). Start with one working \(k\)-team at cost \(E_k\) and keep its awards. Add one unit of each missing original type to an award. The stock already contains such units, so this uses at most the original budget, and the \(k\) awards now cover \(M\). Each outsider \(i\) values them in total at least \(v_i(M)\ge n\mu_i\). Since \(k<n\), their average value to her exceeds \(\mu_i\). By averaging, she can name one award she accepts.

There are fewer outsiders than awards. Give the entire stock to the recipient of an unnamed award. The original team still works. Each outsider can replace the recipient of the award she named, with the host still present, since her award is not the host's. Thus everyone has a meeting at cost at most \(E_k\), and \(B_k\le E_k\). Together with~\eqref{eq:div} this gives \(E_k=B_k\), and an optimal placement has a single host.

For \(2\le k\le n/2\), the partial allocation theorem of Hosseini and Searns~\cite[Theorem 3, extended version]{partial} gives any prescribed group of at most \(\lfloor 2n/3\rfloor\) agents their original shares, that is, their MMS, from \(M\). Choose a host and let each other person join a team containing that host. All these teams can use \(M\), which the host holds in full, so \(B_k=0\) and \(E_k=B_k\). The same argument covers pairs for \(n\ge3\). When \(n=2\), one agent makes her MMS partition and the other chooses first.
\end{proof}

The common host also lets us use results on the \emph{one-out-of-\(d\) share}, defined by using \(d\) parts in the MMS formula. The share can only decrease as \(d\) grows, since merging parts cannot lower the minimum. For additive values, Akrami, Garg, Sharma and Taki~\cite[Theorem 1]{ordinal} guarantee this share to \(k\) recipients for \(d=4\lceil k/3\rceil\). Feige and Grinberg~\cite[Theorem 2.1]{fg} give the same guarantee for \(d\ge k+46(1+\log_2 k)^2\). If \(n\) is at least the stated \(d\), the one-out-of-\(d\) share of each agent is at least her MMS. Thus either \(n\ge4\lceil k/3\rceil\) or \(n\ge k+46(1+\log_2 k)^2\) also suffices for \(B_k=0\) when \(k\ge2\).

\paragraph{The cost of insisting on every pair.}
Participation is free for pairs. Requiring every pair to work is another matter. Write \(\log_2^* n\) for the number of successive base-two logarithms needed to reach a value at most one. Farhat~\cite[Theorem 1]{farhat} gives, for every sufficiently large \(n\), two additive valuations on \(3n\) goods for which each agent has an MMS partition into triples and \(S\ge(\log_2^* n-3)/444\). By Theorems~\ref{thm:pairs} and~\ref{thm:oneall}, these instances satisfy
\[
                  B_2=0,\qquad T_2=S\ge\frac{\log_2^* n-3}{444}.
\]
Thus the cost difference is unbounded even along odd populations. The bound grows very slowly.

The same examples explain why leaving a fixed number of agents out need not suffice. If \(r\) agents are absent, give each a triple from her own partition, buying at most three units per missing agent~\cite[Corollary 1 and its proof]{farhat}. Any allocation for the agents present then extends to one for everybody. Hence \(B_{n-r}=E_{n-r}\ge S-3r\) for \(0\le r\le n-2\).

\section{The worst-case cost of a promise}\label{sec:costs}

We return to arbitrary monotone values. How many copies per original suffice regardless of the number of goods? For fixed \(n,k\), let \(\alpha_{n,k},\beta_{n,k},\gamma_{n,k}\) be the suprema of \(E_k/m,B_k/m,T_k/m\), respectively, over all such instances. A bound \(c\) on one of these fractions guarantees at most \(\lfloor cm\rfloor\) extra copies, since costs are integers. Write
\[
                    p=1/n,\qquad q=1-p,\qquad y_+=\max\{y,0\}.
\]
Table~\ref{tab:pairs} gives the answer for pairs. With \(e\) the base of the natural logarithm, the middle cost is asymptotic to \((1-e^{-1})/n\). The last tends to \(1/e\).

\begin{table}[ht]
\centering
\begin{tabular}{@{}lcc@{}}
\toprule
Promise & Worst-case copies per original & Copies for \(n=4,\ m=256\)\\
\midrule
One pair & \(p^2\) & 16\\
A partner for each agent & \(p(1-q^{n-1})\) & 37\\
Every pair & \(q^n\) & 81\\
\bottomrule
\end{tabular}
\caption{One instance, the grid below, attains all three bounds. The placement can be chosen separately in each row.}\label{tab:pairs}
\end{table}

\subsection{Random bundles and the grid}\label{sec:grid}

We use two constructions of Akrami et al.~\cite[Section 3.1]{akrami}, one for upper bounds and one for lower bounds.

For the upper bounds, choose one part of each agent's MMS partition independently and uniformly. For a particular good, \emph{mark} an agent if her chosen part contains the good. Every good lies in exactly one part, so marks are independent across agents, each with probability \(p\). We need no independence across goods.

For the lower bounds number the agents from 1 to \(n\). The \emph{grid} has one good for each point \(z\in[n]^n\), so \(m=n^n\). Agent \(i\)'s slice of label \(a\) is \(P_{ia}=\{z:z_i=a\}\). Set
\[
                     v_i(A)=\max_{a\in[n]}|A\cap P_{ia}|.
\]
The \(n\) slices partition the goods and give her the largest possible value \(n^{n-1}\) on each part. So this is her MMS, and an acceptable bundle must contain an entire slice. For any one choice of label per agent, a uniform grid point lies in the agents' chosen slices independently with probability \(p\).

For \(n=2\) these slices are the rows and columns of a two-by-two square. The first agent needs a whole row and the second a whole column. Their choices always intersect in one good. Exactly one extra copy is needed.

\begin{proposition}\label{prop:one}
For one meeting, \(\alpha_{n,k}=kp-1+q^k\), even if the team is specified in advance.
\end{proposition}
\begin{proof}
Choose a random part per team member. For a given good, let \(D\) be the number of members whose chosen parts contain it. If \(D\) request the good, buy \((D-1)_+\) copies. Since \(D\) is a sum of \(k\) independent marks, the mean number of copies per good is
\[
                   \E D-\Pr(D>0)=kp-1+q^k .
\]
Some choice costs at most the mean total. Store everything with a team member, so that the team can divide it.

For the reverse bound, work on the grid and let any team work under any placement. Fix a complete slice from each member's award. At a uniform point the number of these slices containing it has the same distribution as \(D\), whatever team and labels were chosen. The stock of each point must cover these requests. So the mean number of extra copies per good is at least the same quantity.
\end{proof}

At \(k=n\) we recover the simultaneous fraction \(q^n\) of Akrami et al.~\cite{akrami}. From now on an agent may take different slices at different meetings.

\subsection{Choosing the meetings}\label{sec:tree}

A participation plan is a family of \(k\)-teams that covers \(N\), and we record it in a tree. A rooted tree has a distinguished vertex called the root. Count depth in vertices, beginning with one at the root. A leaf has no children. Let \(\mathcal T_{n,k}\) consist of rooted trees on \(N\) in which every leaf has depth \(k\). The paths from the root to the leaves then have \(k\) vertices and cover \(N\), so they can serve as the teams. Mark the vertices independently with probability \(p\), thinking of a mark as a request for one particular good. Write \(R_T\) for the largest number of marks on a path from the root to a leaf of \(T\). Such a path represents a meeting, and \(R_T\) is the largest demand for one good in any of the meetings.

\begin{theorem}[Participation]\label{thm:tree}
For \(2\le k\le n\),
\[
                  \beta_{n,k}=\min_{T\in\mathcal T_{n,k}}\E (R_T-1)_+ .
\]
A minimizing tree gives a plan attaining this worst-case guarantee on every instance. Store all units with the root, use the paths to the leaves as teams, and give each agent the same bundle whenever she attends. The grid attains the bound even when agents may change bundles.
\end{theorem}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1.14cm,y=.83cm,every node/.style={font=\small},
v/.style={circle,draw,fill=white,inner sep=1.5pt,minimum size=17pt},hit/.style={v,fill=navy,text=white,draw=navy}]
\draw (0,0)--(-1,-1)--(-1,-2) (0,0)--(1,-1)--(1,-2);
\node[v] at (0,0) {1}; \node[hit] at (-1,-1){2}; \node[v] at (1,-1){3};
\node[hit] at (-1,-2){4}; \node[hit] at (1,-2){5};
\node at (0,-2.75){Teams \(\{1,2,4\},\{1,3,5\}\)};
\begin{scope}[xshift=6.2cm]
\draw (0,0)--(0,-1) (-1.3,-2)--(0,-1)--(1.3,-2) (0,-1)--(0,-2);
\node[v] at (0,0) {1}; \node[hit] at (0,-1){2};
\node[v] at (-1.3,-2){3}; \node[hit] at (0,-2){4}; \node[hit] at (1.3,-2){5};
\node at (0,-2.75){Teams \(\{1,2,3\},\{1,2,4\},\{1,2,5\}\)};
\end{scope}
\end{tikzpicture}
\caption{Two ways to cover five agents by triples. The filled vertices request the same good. Each plan needs two units in this outcome. If only 2 and 5 request the good, the left plan needs one unit and the right plan needs two.}\label{fig:teams}
\end{figure}

The two trees in Figure~\ref{fig:teams} have the same demand for the marks shown, but not for every outcome. We choose the tree before seeing the marks, minimizing the average. For a particular instance a different family of teams might cost less.

\begin{proof}
{\interlinepenalty=10000 For the upper bound take any tree and choose one random part independently for each agent as in Section~\ref{sec:grid}. For each good keep \(\max\{1,R_T\}\) units at the root, using the marks for that good. Every path has enough units of every good, so this serves every path and covers every agent. The expected total cost is \(m\E(R_T-1)_+\), so some choice achieves the bound.\par}

For the converse, take any placement on the grid that provides participation. Select a family of working teams covering \(N\), called a \emph{cover}. Choose one successful division per team. For every occurrence of an agent in a team choose a complete slice in her award. In general an agent may receive different slices in different teams. We reduce the resulting lower bound on the stock to a tree in three steps.

\paragraph{One label per person.}
Join two teams when they share an agent. The connected components \(\mathcal C_1,\ldots,\mathcal C_\ell\) of this graph use disjoint sets of agents, hence disjoint stock, since a team can only use units held by its members. For a grid point \(z\), let \(D_C(z)\) be the number of selected slices in team \(C\) that contain \(z\). Team \(C\) alone needs \(D_C(z)\) units of \(z\), so the total stock of \(z\) is at least
\begin{equation}\label{eq:envelope}
                 L(z)=\max\left\{1,\sum_{j=1}^{\ell}
                                      \max_{C\in\mathcal C_j}D_C(z)\right\}.
\end{equation}
We show that giving agent \(i\) one common label in all her teams cannot increase the sum of \(L(z)\) over the grid. Fix all coordinates except \(z_i\). Temporarily remove her requests and call the resulting bound \(L_0\). When \(z_i=a\), only the teams where \(i\) chose label \(a\) have a request from her. Let \(\delta_a\) be the corresponding increase over \(L_0\). With several labels, the sum of the bounds over the \(n\) values of \(z_i\) is \(nL_0+\sum_a\delta_a\). If she used one common label, all her requests would occur at one value of \(z_i\). The increase there would be \(\max_a\delta_a\), not their sum. Indeed, they all lie in one component, and one team attaining the new maximum witnesses any increase. This also works with the floor at one, or with a single maximum over all teams. So the sum becomes \(nL_0+\max_a\delta_a\) and can only decrease. Repeat for all agents.

This operation changes a lower bound. We do not need the new slice choices to be feasible for the starting placement. At a uniform grid point, team demands now count independent marks on the agents.

\paragraph{Joining components.}
Choose an agent \(a\) in a team of the first component. In each other component pick a team \(C\), remove one member of \(C\) and insert \(a\) to form an additional team. Keep the old teams. Since \(k\ge2\), the enlarged cover is connected. Each new demand is bounded by the sum of the old maxima in the two components it joins: it comes from \(C\) and from the one label of \(a\). Thus \(L(z)\) dominates the maximum demand in the new cover, with a floor of one.

\paragraph{Making a common root.}
We use the shifting inequality of Keough and Radcliffe~\cite[Lemma 8 in the arXiv version, proved inside Proposition 13 in the journal version]{shift}. We must choose the two vertices so as to preserve coverage and connectivity. If some team misses \(a\), follow a chain of intersecting teams from one containing \(a\) to one missing \(a\). Stop at the first step that leaves \(a\) behind. Choose a member \(j\) shared by the two teams at that step. In every team containing \(j\) but missing \(a\), replace \(j\) by \(a\). Remove each replaced team even when the new team was already present, and keep just one copy of each team. The member \(j\) still meets \(a\) in an unchanged team. Intersections through other members survive, and all teams formerly joined through \(j\) now meet through \(a\). The new cover stays connected.

We claim that for each integer \(r\), the probability that the maximum demand is at least \(r\) cannot increase. Condition on all marks outside \(\{a,j\}\). If both or neither are marked, nothing changes. Given exactly one mark, its two locations are equally likely. Teams containing both or neither have the same demand in the two cases. If a team already reaches \(r\) without the mark, both cases succeed before and after. If a team containing both vertices has \(r-1\) outside marks, both locations also succeed. Otherwise we need to mark the sole member of \(\{a,j\}\) in some team with \(r-1\) outside marks. The shift moves all such opportunities from \(j\) to \(a\), keeping any already at \(a\). The number of successful locations cannot increase.

Each shift reduces the number of teams missing \(a\). Once all contain \(a\), remove it and separate the remaining sets into connected components. Repeat the argument in each component until the sets are singletons. At each stage the component maxima depend on disjoint sets of marks. Lowering their individual tail probabilities can only lower those of their maximum. Adding back the independent root mark preserves the comparison.

Attaching the resulting trees below \(a\) gives precisely root-to-leaf paths with \(k\) vertices. The mean extra stock of the starting placement is at least \(\E(R_T-1)_+\) for this tree. This gives the lower bound.
\end{proof}

\subsection{Pairs and triples}

A star consists of a center joined to each of the other vertices, with no other edges. For pairs this is the only possible shape, with the root at the center. The root is the host and every other agent meets the host alone. An extra unit is needed exactly when the root and at least one other agent are marked. Hence
\begin{equation}\label{eq:pair}
                         \beta_{n,2}=p(1-q^{n-1}).
\end{equation}
This gives the middle row of Table~\ref{tab:pairs}. For triples we must decide how many guests should share a common partner besides the host. This is a weighted independent-set problem on a union of stars. An independent set contains no adjacent vertices. For a related extremal bound with a minimum degree constraint, see Engbers~\cite[Sections 3 and 6]{engbers}.

\begin{theorem}[Triples]\label{thm:triples}
For \(n\ge3\), write \(n-1=2a+3b\) with integers \(a\ge0\) and \(b\in\{0,1\}\). Then
\[
 \beta_{n,3}=p(1-q^{n-1})+1-(1-p^2)^a(q+p q^2)^b.
\]
After removing the root, an optimal tree consists of \(a\) disjoint edges and, if \(b=1\), one three-vertex star rooted at its center.
\end{theorem}

For instance, in Figure~\ref{fig:teams} the left tree is optimal. The proof in Appendix~\ref{app:scale} compares the probabilities that the marked guests form an independent set in each of the stars.

\subsection{How the cost grows with the team}

Write \(a_n\sim b_n\) when \(a_n/b_n\to1\).
\begin{theorem}\label{thm:scale}
As \(n\) tends to infinity with \(k\ge2\) fixed, \(n\beta_{n,k}\to k/2-e^{-1}\). If \(k\to\infty\) and \(k/n\to0\), then
\[
             \alpha_{n,k}\sim\frac{k^2}{2n^2},
       \qquad \beta_{n,k}\sim\frac{k}{2n}.
\]
\end{theorem}

For instance, when \(k\) is close to \(\sqrt n\), the first two costs per original have orders \(1/n\) and \(1/\sqrt n\). Appendix~\ref{app:scale} proves the theorem by counting marked pairs below the root. We next show that universal service still costs a positive fraction of the originals in the worst case.

\subsection{Universal service}\label{sec:univ}

\begin{theorem}[Universal service]\label{thm:univ}
For every \(1\le k\le n\),
\[
                        \gamma_{n,k}=q^n .
\]
The grid of Section~\ref{sec:grid} attains equality for all \(k\), and the upper bound holds with at most one unit of each type per holder.
\end{theorem}

Store the simultaneous awards of Proposition~\ref{prop:one} with their recipients and any unused originals singly. Every agent then holds her own award, so any \(k\)-team works. This proves the upper bound. By~\eqref{eq:div} the grid attains equality if \(k\mid n\). For other sizes the lower bound is a worst-case statement. Individual instances can be cheaper by Theorem~\ref{thm:gap}.

\begin{proof}
Work on the grid and assume \(k\) does not divide \(n\). Set \(s=k\lfloor n/k\rfloor\). Then \(n/2<s<n\), since \(n-s<k\le s\). Every group of size \(s\) can divide its stock fairly by splitting into disjoint teams. Choose a division for each such group \(C\) and a slice label for each of its members. Write \(D_C(z)\) for the number of these slices containing point \(z\).

If each agent uses one label throughout, fix \(z\) and let \(J\) be the number of agents whose slices contain it. Sum the stock constraints over all groups. Each holder and each claimant occur \(\binom{n-1}{s-1}\) times, so there must be at least \(J\) units of \(z\). Averaging \((J-1)_+\) over the grid gives \(q^n\).

Suppose instead that agent \(i\) uses at least two labels. For each point use only the lower bound
\[
                         L(z)=\max\{1,\max_{|C|=s}D_C(z)\}.
\]
As in the proof of Theorem~\ref{thm:tree}, merging one agent's labels cannot increase the sum of \(L(z)\). Merge all labels except those of \(i\), and call the resulting sum \(\Sigma\). We compare \(\Sigma\) with the sum \(\Sigma'\) after merging hers too. The merged sum \(\Sigma'\) falls short of the simultaneous count by a total \(\Delta\), and \(\Sigma\ge\Sigma'+G\) for a gain \(G\) computed below. So the stock costs at least \(n^nq^n\) extra copies whenever \(G\ge\Delta\).

\paragraph{How much can the fully merged bound miss?}
After a full merger the largest group demand is \(\min(J,s)\). Relative to the simultaneous count, which requires \(J\) units, this bound misses a total of
\begin{equation}\label{eq:loss}
 \Delta=n^n\E(J-s)_+\le \frac{n^n}{(s+1)!}.
\end{equation}
In fact \(J\) is a sum of \(n\) independent marks and \((J-s)_+\le\binom J{s+1}\), whose expectation is \(\binom n{s+1}p^{s+1}\).

\paragraph{The cost of changing labels.}
The gain is at least
\[
                           G=(s-2)(n-1)^{n-2}.
\]
To see this, recall that any two \(s\)-sets containing \(i\) can be joined by exchanging one other member at a time. Hence there are two groups using different labels for \(i\) and sharing \(s-2\) other members. Fix all coordinates except \(z_i\) so that exactly one of those shared members is marked and no one else outside \(i\) is marked. There are \((n-1)^{n-2}\) such settings for each choice of the marked member. The two labels each give a value of \(z_i\) for which \(L(z)=2\). After merging, only one value does. On every other choice of outside coordinates the merger has nonnegative savings. It remains to compare \(G\) with \(\Delta\).

For \(s=3\), the possible values \(n=4,5\) give \((\Delta,G)=(1,9),(22,64)\) directly. For \(s\ge4\), using \(n\le2s-1\),
\[
 \frac{G}{n^n}=\frac{s-2}{n^2}q^{n-2}>
 \frac{s-2}{3(2s-1)^2}\ \ge\ \frac1{(s+1)!}.
\]
The strict inequality uses \(q^{n-2}>e^{-1}>1/3\). The last inequality holds at \(s=4\), and the ratio of its left side to its right side grows by a factor of \((s+2)\frac{s-1}{s-2}(\frac{2s-1}{2s+1})^2>1\) at each step. Thus \(G\ge\Delta\) in all these cases.

\paragraph{Three agents.}
It remains to treat \(s=2,n=3\). Call a point a collision for a pair if both members' chosen slices contain it. Each of the three pairs has three collision points. Two pairs have a common collision point precisely when their shared agent uses the same label in both, and then they have exactly one. If at least two agents change labels, the union therefore has at least eight points, each needing two units. That is \(3^3q^3=8\) extra copies.

If just one agent changes labels, there are two distinct intersections and no triple intersection. The union has seven points. At either intersection two pairs each demand two units, and the third pair demands one. Since each holder belongs to two pairs, the five requests require at least three units there. The other five points need two units each. This gives at least eight extras in total, as required by \(3^3q^3=8\).
\end{proof}

For \(n=4\) the grid has \(4^4=256\) points. Proposition~\ref{prop:one}, equation~\eqref{eq:pair} and Theorem~\ref{thm:univ} give the three counts in Table~\ref{tab:pairs}. In general \(\gamma_{n,k}\to1/e\), even if \(k\) varies with \(n\).

\paragraph{Coverage valuations suffice.}
The grid bounds already hold for coverage valuations as defined in Section~\ref{sec:six}. To see this, replace the grid valuation of each agent by the following feature count. A feature chooses one point from each of her slices. A point supplies all features choosing it. With \(L=n^{n-1}\) points per slice, the number of features covered by \(A\) is
\[
                    L^n-\prod_{a=1}^n (L-|A\cap P_{ia}|),
\]
since a feature is missed exactly when each of its points lies outside \(A\). All features are covered precisely when \(A\) contains a whole slice. The slices themselves certify the maximum as the new MMS, so the acceptable sets have not changed. In particular, even for submodular values, the simultaneous worst case is \(m q^n\) copies on this instance with \(m=n^n\). See Akrami et al.~\cite[Section 3.3]{akrami} for their submodular lower bound.

\section{Open questions}\label{sec:open}

For additive values we have \(T_k=S\) whenever \(k\mid n\) or \(k=2\). Theorem~\ref{thm:gap} gives examples with \(T_k=0<S=1\) for all other \(2\le k<n\) except
\[
                         n=ak+1,\qquad a\ge3,\quad k\ge3 .
\]
Does each remaining pair of parameters admit a saving? The first case is ten agents meeting in triples. Lemma~\ref{lem:realize} reduces any fixed case to a finite problem. The cycle argument for two disjoint teams uses the fact that once one team alternates around the cycle, almost all remaining vertices belong to the other team. With three disjoint teams that conclusion is lost.

For monotone values the participation cost is an optimization over rooted trees. For which \(n,k\) is it optimal to place as many disjoint paths as possible below a common root, completing a short last path by sharing an initial segment with another? For \(k=3\), Theorem~\ref{thm:triples} gives such a tree. A formula for general \(k\) would remove the optimization in Theorem~\ref{thm:tree}.

\clearpage
\appendix

\section{Realizing the list of pieces}\label{app:realize}

We prove the remaining implication of Lemma~\ref{lem:realize}, from (ii) to (iii). Given blocking scores, we want positive additive item values that make every listed team division work. The difficulty is to prevent a new partition, assembled from fragments of different divisions, from serving everyone.

Kurokawa, Procaccia and Wang~\cite[Lemma 2.2 and the construction following it]{kpw} use common base values to force rows or columns, then perturb them for individual agents. Here each division has its own set of holders. Two divisions must be usable together exactly when those sets are disjoint. We proceed in the same way. We first build the goods and common base weights, then set the individual values as small perturbations of the weights. We give the details for two auxiliary divisions. The version with just one, which we need in Appendix~\ref{app:sharp}, omits the second.

\subsection{Goods and labels}

Number the holders \(0,\ldots,n-1\). For each \(C\in\calC\) include one division on \(C\). Add two auxiliary divisions \(U,V\) on all of \(N\), and call these the full divisions. For the version with just one auxiliary division omit \(V\). Write \(S_F\) for the set of holders in division \(F\) and \(s_F=|S_F|\). Give the members distinct labels \(0,\ldots,s_F-1\) within \(F\). The label of a member plays the role of her name on the piece \(B^C_j\).

A good at holder \(j\) is a tuple \(z\) with one entry \(z_F\) for each \(F\) involving \(j\). Its identity includes \(j\), so the same tuple at two holders gives two goods. The piece of label \(a\) in division \(F\) consists of all goods at holders in \(S_F\) with \(z_F=a\). Call these pieces and the primary piles \(H_j\) the \emph{named pieces}. The weights below give each named piece total weight one.

Taking all possible tuples would be expensive. We need only individual changes, and witnesses that any two labels of divisions sharing a holder occur together at such a holder. The latter requirement is the pair coverage used in mixed covering arrays~\cite{arrays}. Here is a direct construction.

Let \(2\le K<n\) bound the proper team sizes, let \(d_j\) count the proper teams containing \(j\), and put \(D_j=\sum_{F:j\in S_F}(s_F-1)\), the number of nonzero labels in the divisions involving \(j\). At \(j\) keep the following tuples, merging repetitions.
\begin{enumerate}
\item Include the all-zero tuple and every tuple changing just one entry to any of its other labels. This uses \(1+D_j\) tuples.
\item For each \(0\le r<n\) and \(0\le x<K\), assign \(z_U=r\), \(z_V=(r+j)\bmod n\) when \(V\) is present, and \(z_F=x\bmod s_F\) in each proper division. As \(x\) ranges over \(0,\ldots,K-1\) and \(K\ge s_F\), this pairs every full label with each proper label at every relevant holder. Full labels \(u,v\) meet at holder \(j=(v-u)\bmod n\).
\item If \(d_j\ge2\), assign the proper divisions at \(j\) distinct binary strings of length \(\lceil\log_2 d_j\rceil\). For each bit position and \(0\le x,y<K\), use \(x\bmod s_F\) for the proper divisions with bit zero and \(y\bmod s_F\) for those with bit one. Set the full labels to zero. Two different strings differ in some bit, so every pair of proper labels occurs.
\end{enumerate}
In particular, every label occurs at each holder involved in its division. Every piece of a division intersects every piece of any other division sharing a holder with it.

\subsection{Positive weights with the right totals}

We now assign a positive rational weight \(u\) to every good, so that each pile and each piece has total weight one. At each holder \(j\), give the required tuples equal positive rational weights of total less than \(1/n\). In each coordinate \(F\), each label should end with weight \(1/s_F\) at this holder. The deficits are positive. In every coordinate their sum is the same remaining mass, namely one minus the mass already assigned at \(j\).

Take an interval of this remaining length. For each coordinate, cut the interval into consecutive parts of lengths equal to its label deficits, in label order. Overlay the cuts for all coordinates. On each resulting subinterval the labels specify a single tuple. Add the length of that subinterval to the corresponding tuple, creating the good if necessary. There are at most \(D_j\) cuts, hence at most \(1+D_j\) additional goods.

The resulting positive rational weights \(u\) give each holder mass one. Each piece of division \(F\) gets \(1/s_F\) from each of \(s_F\) holders, so also has mass one. The total number of goods is at most
\[
       \sum_{j\in N}\left(2+2D_j+nK+
                   K^2\lceil\log_2\max\{1,d_j\}\rceil\right).
\]
The four terms count the tuples of item 1, the added goods, the tuples of item 2 and those of item 3. Since \(D_j\le 2(n-1)+(K-1)d_j\) and \(\sum_jd_j=\sum_{C\in\calC}|C|\), this proves the size bound. It counts goods, regardless of the bit lengths of their values.

\subsection{Which sets can weigh one?}

We next perturb \(u\) slightly, so that we can tell which sets of goods can have weight one. Let \(A\) have the indicator vectors of the named pieces as rows and let \(\ind\) be the all-ones vector. Thus \(Au=\ind\). We claim that there are positive rational weights \(w\) with \(Aw=\ind\) such that any set of weight one has its indicator in the row span of \(A\). To see why, take any indicator outside the span. Some vector in the kernel of \(A\) changes its weight, so asking that it weigh one cuts out a proper hyperplane of the solution space. Finitely many such hyperplanes can be avoided arbitrarily close to \(u\).

For an explicit choice, take a common denominator \(L\) of \(u\) and an integer basis \(b_1,\ldots,b_r\) of the kernel over the rationals, obtained by clearing denominators. Let \(D\ge1\) bound the absolute entries of these vectors. For an integer \(B>1+2LmD\), put
\[
                         w=u+\sum_{h=1}^r B^{-h}b_h .
\]
Every subset weight changes by at most \(mD/(B-1)<1/(2L)\). Positive weights stay positive, and no subset of initial weight different from one acquires weight one, since such weights are multiples of \(1/L\). Now take a subset of initial weight one whose indicator is outside the row span. Its dot product with some basis vector is nonzero. At the first such index \(h\), the change has magnitude at least \(B^{-h}\), since the indicator has entries 0 and 1, the basis vectors have integer entries, and their dot product is a nonzero integer. The later changes sum in absolute value to at most \(B^{-h}mD/(B-1)\), so they cannot cancel it.

It remains to understand a zero-one indicator in the row span. On a full product, a zero-one function that is a sum of single-coordinate functions depends on at most one coordinate~\cite[Theorem 7.1]{filmus}. We need a version for the much smaller set of tuples above. The rows of \(A\) are indicators of piles, which depend only on \(j\), and of pieces, which depend only on one coordinate \(z_F\). So write the indicator as
\[
                  h(j,z)=c_j+\sum_{F:j\in S_F} f_F(z_F),
                         \qquad f_F(0)=0 ,
\]
absorbing constants into the \(c_j\). The all-zero tuples give \(c_j\in\{0,1\}\). The single changes give \(f_F(a)\in\{0,1-2c_j\}\) for every \(j\in S_F\). Thus, at each holder, all nonzero contributions have the same sign.

Suppose two nonconstant coordinates have a holder in common. Choose a label with a nonzero contribution from each coordinate. The construction provides a tuple at some common holder with both chosen labels. The other contributions there cannot cancel them. The indicator would be at least two or at most minus one, a contradiction.

The nonconstant coordinates therefore involve disjoint sets of holders. A nonzero \(f_F(a)\) fixes \(c_j\) on all of \(S_F\), so the indicator chooses the same labels throughout this set. Elsewhere it takes an entire pile or nothing. The set is a disjoint union of named pieces. It has weight one exactly when it consists of one piece.

In a partition into sets of weight one, using one piece of a division rules out every overlapping division and every primary pile of its members, by intersection. The other pieces of that division must cover the remaining goods at its holders. Consequently the only partitions are the selections of Section~\ref{sec:matching} and the full auxiliary divisions.

\subsection{Assigning the item values}\label{app:values}

It remains to turn the scores into values. For each agent \(i\), prescribe a signed correction on each pile \(H_j\) and on each label of each division. In each division the label corrections must sum to the pile corrections over the participating holders. This is the only restriction. Realize them as follows. Put the correction of each pile on its all-zero tuple and zero on its other goods. For each division choose one participating holder. Transfer the prescribed correction of each nonzero label from that holder's all-zero tuple to the tuple changing just that coordinate to this label. A signed transfer can be negative. Both goods lie in the same pile and in the piece of label zero of every other division, so the transfer preserves all pile totals and all other division totals. The zero label has the right correction by summation.

For Lemma~\ref{lem:realize}, use \(a_{ij}\) on pile \(H_j\). In a proper division give all rejected labels equal negative corrections of sufficiently large magnitude and the approved label the positive balance. This applies to members as well as outsiders. In particular, if
\(i\in S_F\), there is exactly one approved label, namely the label
of \(i\). If the division has \(s_F\ge2\) pieces and the total
pile correction is \(a_i(S_F)\), take \(-L\) on each of the other
\(s_F-1\) pieces, with \(L>0\) large enough that
\(a_i(S_F)+(s_F-1)L>0\). The latter is the correction on the member's
own piece. This gives the required signs even if her total pile
correction on the team is negative. The single-coordinate transfers
above realize these corrections for each agent separately. If no label is approved, the total is negative and we split it equally. In \(U\) give agents 0 and 1 the label corrections \((n-1,-1,\ldots,-1)\) and all other agents zero. In \(V\) restrict agents 2 and 3 instead. The required totals are zero in both full divisions.

Let \(d_i(g)\) be the resulting correction on good \(g\). Give agent \(i\) additive item values
\[
                     v_i(\{g\})=w(g)+\eps d_i(g).
\]
Choose rational \(\eps>0\) small enough that every item value exceeds \(\eps\) and every set of weight below one has value below \(1-\eps/2\) to every agent. There are only finitely many goods, subsets and agents.

Each agent values \(M\) at \(n\). One of the two full divisions has every piece worth one to her, so \(\mu_i=\pi_i=1\). Every required team can use its own division, since each member's own piece is worth more than one. Any simultaneous MMS allocation of the originals would need \(n\) pieces of base weight at least one. Since the total is \(n\) and all weights are positive, it must partition the goods into \(n\) sets of weight one, each a named piece by the choice of \(w\). The blocking property excludes all proper selections. Each full division has two agents who require the same label.

Finally, assign \(U\) in label order, so that agent \(j\) receives the piece labelled \(j\). All are worth one except the piece of agent 1, who falls short by \(\eps\). Give her a copy of any good outside her piece. Its value to her exceeds \(\eps\), so it more than covers the deficit. Thus \(S=1\), completing the proof of Lemma~\ref{lem:realize}.

\section{How high can one target be?}\label{app:sharp}

\begin{proof}[Proof of Proposition~\ref{prop:sharp}]
Use the construction of Appendix~\ref{app:realize} with all pairs and a single full division \(U\). The construction of the named pieces and weights also works for \(n=3\). This time the corrections on the piles, in order beginning at 0, are
\[
                (-1,1,-2,\ldots,-2)\quad\text{for agent 0},\qquad
                (n-1,-1,\ldots,-1)\quad\text{for each other agent}.
\]
For each agent use her row sum divided by \(n\) on every label of \(U\).

In each pair, give each member a positive correction on her own label and a negative correction on the other, adding to her two pile corrections. This is possible by making the negative correction large enough in magnitude. For a pair \(\{0,j\}\), every outsider gives label 0 correction \(-1\) and label \(j\) correction \(n-1\). In every other pair, each outsider divides her pair sum equally between the labels. All these latter sums are negative.

Realize the corrections and choose \(\eps\) as in Appendix~\ref{app:values}. Every pair works at target one for both members. The full division shows that all MMS values equal the respective proportional shares. This gives one to everyone except agent 0, whose share is
\[
                         1-\frac{2(n-2)}n\eps <1-\eps/2 .
\]
Agent 0 values her own pile at \(1-\eps\), pile 1 at \(1+\eps\), and every other pile at \(1-2\eps\). Thus \(b_0=1-\eps/2\). For \(j\ge2\), the specified division of \(\{1,j\}\) gives two pieces each worth \(1-\eps/2\) to agent 0. The average lower bound shows \(d_0(1,j)=1-\eps/2\), proving \(c_0=b_0\).

To attain this value, give agent 0 the piece labelled 1 in the meeting of 1 and 2. Agent 2 keeps her piece. Agent 1 takes \(H_0\). Pair off all remaining agents.

Any strict improvement for 0, keeping everyone else at one, still forces a partition into named pieces. The full division fails, since its pieces are worth \(\pi_0\) to agent 0. Consider a selection of pairs. It leaves an odd number of piles. At these targets only \(H_0,H_1\) are acceptable to anyone: \(H_0\) to the agents other than 0, and \(H_1\) to agent 0 alone. So exactly one pile remains, and its holder is the only agent outside the selected pairs. If it is \(H_0\), agent 0 is in a selected pair and values every available piece at most \(1-\eps/2\). If it is \(H_1\), only agent 0 can take it. But then 0 is in a selected pair, and no other agent accepts the piece labelled 0 in that pair. That piece would be unused, a contradiction.
\end{proof}

\subsection*{A small example at the proportional share}

In the preceding construction the bound exceeds agent 0's proportional share. The following example shows why one cannot allow even a small increase above proportionality in Theorem~\ref{thm:pairs} without a further condition. Unlike the nine-good example of Feige, Sapir and Tauber~\cite{fst}, this instance admits a simultaneous MMS allocation.

The table lists additive item values. Each digit in a bundle denotes one good.
\begin{center}
\begin{tabular}{@{}lrrrrrrrrrl@{}}
\toprule
&1&2&3&4&5&6&7&8&9& Equal-value partition\\
\midrule
Alice &7&8&11&7&8&11&7&7&12& \(123,\ 456,\ 789\)\\
Ben   &7&10&11&6&10&10&6&8&13& \(125,\ 346,\ 789\)\\
Cara  &7&10&13&6&9&12&5&7&12& \(138,\ 267,\ 459\)\\
\bottomrule
\end{tabular}
\end{center}
The row sums are \(78,81,81\). The indicated partitions attain the averages, so MMS and proportional shares coincide at \(26,27,27\). At these targets the simultaneous allocation \(123\mid789\mid456\) works, with the bundles going to Alice, Ben and Cara in that order.

Now choose \emph{any real} \(0<\delta\le1\). Keep the same values, set the targets to \(26+\delta,27,27\) and place the goods as \(123\mid456\mid789\), again in that order. Use the following divisions, in the order of the named participants.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Meeting & First award & Second award & Values received\\
\midrule
Alice and Ben &346&125&\(29,27\)\\
Alice and Cara &279&138&\(27,27\)\\
Ben and Cara &789&456&\(27,27\)\\
\bottomrule
\end{tabular}
\end{center}
So every pair works at the raised targets. The raised target still requires at least 27, since all values are integral. No two goods reach 27 for anyone. A simultaneous allocation would therefore use three triples. To check all possibilities, choose Alice's triple \(A\) worth at least 27 to her, then Ben's triple \(B\) from the remaining goods worth at least 27 to him. Cara must take the complement. The next table gives, for each value of Alice's triple, the number of choices of \(A\), the number of choices of \((A,B)\), and the largest value Cara can then get from the complement.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Alice's value &27&28&29&30&31&34\\
\midrule
Choices of \(A\)&10&1&4&10&4&1\\
Choices of \((A,B)\)&82&4&40&70&12&2\\
Best value for Cara&26&20&26&26&20&18\\
\bottomrule
\end{tabular}
\end{center}
None reaches 27. Thus for every \(0<\delta\le1\), every pair works at the raised targets but all three agents together cannot meet them.

\section{Four agents and all four triples}\label{app:four}

We give the data for Proposition~\ref{prop:four}. Agents 1 and 2 use valuation $X$ and agents 3 and 4 use valuation $Y$. For an integer $L\ge60{,}000$, the table gives coefficients $p_g$ and $e_{t,g}$ for $t\in\{X,Y\}$. Under valuation $t$, good $g$ is worth $L+13p_g+e_{t,g}$. The value of a bundle is the sum of its item values.
\begin{center}\small\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}l*{12}{r}@{}}\toprule
$g$&1&2&3&4&5&6&7&8&9&10&11&12\\\midrule
$p_g$&$-749$&549&203&$-372$&706&$-337$&699&268&$-546$&50&$-388$&$-83$\\
$e_{X,g}$&2&$-2$&$-2$&0&$-1$&2&$-2$&2&1&1&$-2$&$-1$\\
$e_{Y,g}$&0&2&1&$-2$&0&2&0&$-1$&$-2$&0&2&0\\\midrule
$g$&13&14&15&16&17&18&19&20&21&22&23&24\\\midrule
$p_g$&407&$-229$&$-5$&842&$-771$&$-244$&855&$-3$&$-12$&$-140$&$-172$&$-528$\\
$e_{X,g}$&2&$-1$&2&1&$-1$&0&1&0&$-1$&$-2$&1&0\\
$e_{Y,g}$&$-2$&1&$-1$&$-1$&0&2&$-1$&$-2$&2&1&$-1$&0\\\bottomrule
\end{tabular}\end{center}
All three coefficient rows sum to zero over the 24 goods. The two valuations give $M$ value $24L$ and agree on the strict ranking of its goods. Indeed, the $p_g$ are distinct integers and any two corrections differ by at most four. For each valuation the following row gives a partition into four pieces worth $6L$ each. In every piece, the coefficients $p_g$ sum to zero and so do the corrections.
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l*{4}{l}@{}}\toprule
Value & First piece & Second & Third & Fourth\\\midrule
$X$ & 6,7,13,14,21,24 & 4,10,11,15,19,22 & 3,9,12,16,18,23 & 1,2,5,8,17,20\\
$Y$ & 6,8,17,19,20,21 & 1,3,7,11,13,23 & 2,4,9,14,16,18 & 5,10,12,15,22,24\\\bottomrule
\end{tabular}\end{center}
Thus both MMS values equal $6L$, which is also the proportional share. Give holder $j$ the six consecutive goods numbered $6j-5$ through $6j$. The next table gives a division for each triple, with the agent left out in the first column and the awards in increasing order of the members present. The last column gives each recipient's utility minus $6L$, in the same order.
\begin{center}\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}clllr@{}}\toprule
Omitted & First member & Second member & Third member & Excesses\\\midrule
1&7,8,9,15,18,23&10,11,13,16,17,22&12,14,19,20,21,24&$(4,0,0)$\\
2&4,6,13,16,21,24&2,14,15,20,22,23&1,3,5,17,18,19&$(4,0,2)$\\
3&1,2,7,9,10,20&4,8,12,19,22,24&3,5,6,11,21,23&$(0,0,6)$\\
4&5,9,10,11,13,14&1,4,6,7,12,16&2,3,8,15,17,18&$(0,2,3)$\\\bottomrule
\end{tabular}\end{center}
Every award lies in the stock of the team, so all four triples work without copies.

\paragraph{Why a simultaneous allocation fails.}  At $L=60{,}000$, the five most valuable goods together are worth at most 347,463, below the target of 360,000. Increasing $L$ widens that gap. A global allocation must give each agent exactly six goods. Write $p(A)=\sum_{g\in A}p_g$ and $e_t(A)=\sum_{g\in A}e_{t,g}$. A six-set $A$ with $p(A)<0$ is unacceptable since $|e_t(A)|\le12<13$. Since $p(M)=0$, all four sets must have $p(A)=0$. Of the $\binom{24}{6}=134{,}596$ six-sets, 58 satisfy this condition. Of those, 31 are acceptable to $X$ and 32 to $Y$. Two disjoint acceptable $X$-sets have 57 distinct possible unions, and the analogous count is 53 for $Y$. No $X$-union is the complement of a $Y$-union. So agents 1 and 2 cannot leave twelve goods that serve agents 3 and 4. These counts use only the following test. Enumerate all six-sets of zero coefficient sum, filter by the two signs and compare the unions of disjoint pairs by complementation.
\par Finally, give the pieces in the $Y$ row of the partition table to $X,X,Y,Y$ in order. Their excesses are $3,-1,0,0$. Only the second $X$ agent falls short, by one unit. A copy of good 2, which is absent from her piece, suffices. Thus $S=1$, and~\eqref{eq:div} gives $T_1=T_2=T_4=1$.

\section{Evaluating the tree bound}\label{app:scale}

\subsection{The optimal groups of guests for triples}

\begin{proof}[Proof of Theorem~\ref{thm:triples}]
Let \(T\) be a tree whose root-to-leaf paths have three vertices. Removing the root leaves stars of sizes \(s_1,\ldots,s_c\ge2\) with sum \(n-1\). Let \(Y\) be the largest number of marks on a remaining edge. Since the stars cover all \(n-1\) guests, \(Y=0\) exactly when none of them is marked. Write \(I\) for the indicator of a mark at the root. The excess demand is
\[
                  (I+Y-1)_+=I\,\mathbf{1}_{\{Y\ge1\}}+\mathbf{1}_{\{Y=2\}}.
\]
The first term has mean \(p(1-q^{n-1})\) for every shape of the tree. To minimize the second we want the largest possible chance that no edge has both ends marked.

For a star of size \(s\), either the center is unmarked or it is marked and all \(s-1\) leaves are unmarked. The probability of avoiding a doubly marked edge is therefore
\[
                         f(s)=q+p q^{s-1}.
\]
The stars are independent, so the probability of avoiding every such edge is \(\prod_j f(s_j)\).

We now maximize this product. For a fixed number of stars we may put all vertices beyond the required two per star into one star. Indeed, \(\log f(s)\) is convex in real \(s\), as follows by differentiation. Thus moving a vertex from a smaller star of size at least three to a larger star cannot lower the product. It remains to decide how many stars to use. To do so, split a star of size \(s\ge4\) into stars of sizes \(2\) and \(s-2\). The change in their factor is
\[
                f(2)f(s-2)-f(s)=p^2q(2q^{s-3}-1).
\]
As we repeat the splits, \(s\) decreases. The sign can change only from negative to positive. A maximum is therefore attained at an endpoint, either one star or as many stars as possible.

For the latter choice there are \(\lceil(n-1)/2\rceil\) edges. The probability of a doubly marked edge is at most \(\lceil(n-1)/2\rceil p^2\le p/2\) by the union bound. One large star gives \(p(1-q^{n-2})\). For \(n\ge6\), \(q^{n-2}\le(5/6)^4<1/2\), since the derivative of \((x-2)\log(1-1/x)\) is negative for \(x\ge 2\). Hence \(p/2<p(1-q^{n-2})\). For \(n=5\) use \(2p^2<p(1-q^3)\). For \(n=3,4\) there is only one shape. Hence the maximum number of stars is optimal. The stars of sizes two and three have factors \(f(2)=1-p^2\) and \(f(3)=q+p q^2\), giving the stated formula.
\end{proof}

\clearpage
\subsection{Counting marked pairs below the root}

\begin{proof}[Proof of Theorem~\ref{thm:scale}]
Expanding \(q^k\) in Proposition~\ref{prop:one} gives
\(\alpha_{n,k}=\binom{k}{2}p^2+O((kp)^3)\). The claim for \(k=2\) follows from~\eqref{eq:pair}. For \(k\ge3\) we show
\begin{equation}\label{eq:asymptotic}
            \beta_{n,k}=p(1-q^{n-1})+\frac{k-2}{2n}
                              +O\big((k/n)^{3/2}\big).
\end{equation}
The constants in the error bounds are absolute. In any cover with one common holder, let \(Y\) be the maximum number of other marks on a team. If \(H\) includes the holder's mark as well, then
\[
                  \E(H-1)_+=p(1-q^{n-1})+\E(Y-1)_+ .
\]
Indeed, a root mark adds one to the excess just when \(Y\ge1\).

For an upper bound, group the remaining \(n-1\) agents into sets of size \(k-1\), completing a short last set with agents from earlier ones. Add the holder to each set. The excess below the root is at most the sum of the numbers of marked pairs in the sets. Consequently
\[
 \E(Y-1)_+\le \left\lceil\frac{n-1}{k-1}\right\rceil\binom{k-1}{2}p^2
                =\frac{k-2}{2n}+O(k^2/n^2).
\]

For the lower bound take a minimizing tree. Join two nonroot vertices when they occur together on a root-to-leaf path. Each has at least \(d=k-2\) neighbors. Let each vertex choose \(d\) incident edges and retain the union of these choices. The resulting graph still has minimum degree at least \(d\), and at most \(d(n-1)\) edges. An edge with both ends marked implies \(Y\ge2\).

Call vertices of degree greater than \(D=\lceil\sqrt{dn}\rceil\) heavy and the rest light. There are \(h\le 2d(n-1)/D\) heavy vertices. Write \(L\) for the number of edges with two light ends, and \(J\) for the number with one light end.

Conditional on no heavy mark, the probability of a doubly marked edge is at least
\[
                  Lp^2-LDp^3-\tfrac12 L^2p^4.
\]
This follows by truncating inclusion--exclusion after pairs of edges. At most \(LD\) pairs of light edges share a vertex. Conditional on a specified heavy vertex being the only heavy mark, the probability is at least \(1-q^a\ge ap/2\) if that vertex has \(a\) light neighbors. The last bound follows from \(ap\le1\) and the first two terms of inclusion--exclusion. Adding the disjoint cases yields
\begin{align*}
 \Pr(Y\ge2)
 &\ge q^h(Lp^2-LDp^3-L^2p^4/2)+p^2q^{h-1}J/2\\
 &\ge p^2(L+J/2)-O\big((d/n)^{3/2}\big).
\end{align*}
For the second line, \(hp=O(\sqrt{d/n})\), \(L,J\le dn\) and \(1-q^h\le hp\). Replacing the factors \(q^h,q^{h-1}\) in the positive terms by one therefore costs \(O((d/n)^{3/2})\). When \(h=0\) we have \(J=0\). The two subtracted terms satisfy
\[
          LDp^3=O((d/n)^{3/2}),\qquad L^2p^4=O((d/n)^2).
\]
The sum of the light degrees gives \(2L+J\ge d(n-1-h)\). Consequently
\[
         \E(Y-1)_+\ \ge\ \Pr(Y\ge2)\ \ge\ \frac{d}{2n}-O((d/n)^{3/2}).
\]
Together with the upper bound this proves~\eqref{eq:asymptotic}. Multiplying by \(n\) gives the fixed-size limit. If \(k\) grows and \(k/n\to0\), the first term and the error are both \(o(k/n)\).
\end{proof}

\end{document}